\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\partial}
\newcommand{\dhh}{\partial^{(2)}}
\begin{document}
\title[Wilson primes for hyperelliptic coordinate rings]{Wilson primes for coordinate rings\\ of hyperelliptic curves with one point at infinity}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{24 November 2026}
\begin{abstract}
Let $A=\F_q[x,y]/(y^2+h(x)y-f(x))$ be the coordinate ring of a smooth affine curve of genus $g\ge1$ with one point at
infinity ($\deg f=2g+1$, $\deg h\le g$), in any characteristic; $A$ need not be principal. With the Wilson product
$W_d$ of \cite{G1,G2}, a prime element $\pi$ of degree $d$ is called a Wilson prime if $W_d\equiv-1\pmod{\pi^2}$.
We prove that $W_d\equiv-1+\pi\,(E(\pi)+K_\pi D\pi)/(D\pi)^2\pmod{\pi^2}$, so that $\pi$ is a Wilson prime if and
only if $\pi$ divides $E(\pi)+K_\pi D\pi$, where $D$ is the invariant
derivation, $E=(h^2+4f)\,\partial_x^{(2)}+(f'+h'(y+h))\,\partial_x$ is a second order operator written with Hasse
derivatives, the same in every characteristic, and $K_\pi\in A$ is defined by a canonical decomposition; for $d\ge2g$ it is a polynomial in $x$ of degree
less than $g$, given by an explicit recipe in terms of the leading coefficients of $\pi$. This contains the
divisibility criteria of \cite{G1,G2} for the four rings of class number one, and Thakur's criterion for $\F_q[t]$
has the same shape. The statement is confirmed by exact computation on $17$ curves of genus $1,2,3$ in
characteristics $2,3,5,7$.
\end{abstract}
\maketitle

\section{Setting and statements}
Let $k=\F_q$ of characteristic $p$, and $h,f\in k[x]$ with $f$ monic of odd degree $\gamma=2g+1\ge3$ and $\deg h\le g$.
We assume that the affine curve $C\colon F(x,y):=y^2+h(x)y-f(x)=0$ is smooth over $\bar k$. Let $A=k[x,y]/(F)$ and $K$
its fraction field. This is the imaginary model of a hyperelliptic curve of genus $g$ \cite[Chapter 14]{CF}: $C$ has
a unique point $\infty$ at infinity, it is $k$-rational, $A$ is the ring of functions
regular outside $\infty$, a Dedekind domain with $A^\times=k^\times$, and $\deg:=-\ord_\infty$ satisfies $\deg x=2$,
$\deg y=\gamma$ (the condition $\deg h\le g$ is what makes $y^2$ dominate $hy$ at infinity). Let $S=\{0,2,4,\dots\}\cup\{\gamma,\gamma+2,\dots\}$; for $j\in S$ put $m_j=x^{j/2}$ ($j$ even),
$m_j=x^{(j-\gamma)/2}y$ ($j$ odd). The $m_j$ form a $k$-basis of $A$, $\deg m_j=j$; we write $a=\sum_ja_jm_j$, and
$a_j=0$ for $j\notin S$. A \emph{prime element} is a $\pi\in A$ such that $A/\pi$ is a field; its \emph{degree} is
$d=\dim_kA/\pi=\deg\pi\in S$. We do not assume that $A$ is principal.

\begin{definition}\label{def}
For $d\in S$, $d\ge2$, $V_d$ is the $k$-span of the $m_j$ with $j\in S$, $j-d\notin S$, and
$W_d=\prod_{v\in V_d\setminus\{0\}}v$. A prime element $\pi$ of degree $d$ is a \emph{Wilson prime} if
$W_d\equiv-1\pmod{\pi^2}$.
\end{definition}
\begin{lemma}\label{lem:res}
$A=V_d\oplus\pi A$ for every prime element $\pi$ of degree $d$. Hence $V_d\to A/\pi$ is bijective and
$W_d\equiv-1\pmod\pi$.
\end{lemma}
\begin{proof}
The degree of a non-zero element of $V_d$ lies in $S\setminus(d+S)$, which has $d$ elements, and the degree of a
non-zero multiple of $\pi$ lies in $d+S$. So $V_d\cap\pi A=0$ and $\dim V_d=d=\dim A/\pi$.
\end{proof}
The space $V_d$, hence $W_d$ and the notion of Wilson prime, depend on the model, i.e.\ on $x,y$. For the four rings
of class number one this is the definition of \cite{G1,G2}; in $\F_q[t]$ the analogous product is Thakur's $F_d$
\cite{T13,T24}, and the generalisation to other function fields is asked for in \cite[\S7.5, Question (2)]{T24}.

\subsection*{The operators $D$ and $E$}
Put $w=2y+h=\partial F/\partial y$. As $C$ is smooth, $w$ and $f'-h'y=-\partial F/\partial x$ have no common zero,
and $w\neq0$ in $A$ (if $p=2$ and $h=0$, then $f'$ has a root $x_0$ and the point with $x=x_0$ is singular). So $\Omega_{A/k}$ is free on $\omega=dx/w=dy/(f'-h'y)$, which has neither zero nor pole on $C$,
and there is a unique $k$-derivation $D$ of $A$ with $da=D(a)\,\omega$:
\[ Dx=w,\qquad Dy=f'-h'y. \]
For a prime element $\pi$, the zeros of $\pi$ are simple, so $D\pi$ is a unit modulo $\pi$. Let $\dd=\dd^{(1)}$,
$\dhh$ be the first two Hasse derivatives of $K$ with respect to $x$ (a separating element, as $w\ne0$); they are the
coefficients of the $k$-algebra homomorphism $K\to K[[t]]$, $a\mapsto\sum_n\dd^{(n)}a\,t^n$, which extends
$x\mapsto x+t$ \cite{HS}. So $D=w\,\dd$. Define
\begin{equation}\label{E}
E(a)=w^2\,\dhh a+\bigl(f'+h'(y+h)\bigr)\,\dd a,\qquad w^2=h^2+4f .
\end{equation}
If $p$ is odd, $E=\tfrac12(D^2+h'D)$. We shall see (Lemma~\ref{lem:taylor}) that $E$ maps $A$ into $A$. Explicitly, for
$a,b\in k[x]$, with $a^{[2]}=\dhh a$ and $\Delta=h^2+4f$,
\begin{align}
D(a+by)&=\bigl(ha'+2fb'+f'b\bigr)+\bigl(2a'-hb'-h'b\bigr)y,\notag\\
E(a+by)&=\bigl(\Delta a^{[2]}+(f'+hh')a'+(hf'-h'f)b'+(hf^{[2]}-2h^{[2]}f)b\bigr)\label{Eexp}\\
&\quad+\bigl(h'a'+\Delta b^{[2]}+(3f'+hh')b'+(2f^{[2]}+hh^{[2]})b\bigr)\,y.\notag
\end{align}

\subsection*{The element $K_\pi$}
In $A\otimes_kA$ write $a_1=a\otimes1$, $a_2=1\otimes a$, let $\mu\colon A\otimes A\to A$ be the multiplication and
$G=y_1+y_2+h(x_1)$. By Lemma~\ref{lem:R0} below there is a unique $R_0\in A\otimes A$ with
\begin{equation}\label{R0}(x_1-x_2)R_0=(\pi_1-\pi_2)\,G .\end{equation}
By Lemma~\ref{lem:res}, $A\otimes A=(V_d\otimes A)\oplus(\pi A\otimes A)$, so there are unique $R\in V_d\otimes A$ and
$\varkappa\in A\otimes A$ with
\begin{equation}\label{dec} R_0=R+\pi_1\varkappa. \end{equation}
We put $K_\pi=-\mu(\varkappa)\in A$.
\begin{theorem}\label{thm:main}
Let $\pi$ be a prime element of $A$ of degree $d\ge2$. Then
\[ W_d\equiv-1+\pi\,\frac{E(\pi)+K_\pi D\pi}{(D\pi)^2}\pmod{\pi^2}. \]
In particular $\pi$ is a Wilson prime if and only if $\pi$ divides $E(\pi)+K_\pi\,D\pi$.
\end{theorem}
\begin{proposition}\label{prop:K}
Let $d\ge\gamma-1=2g$ and normalise $\pi_d=1$. Let $\rho=\pi\,(y+h)=\sum_n\rho_nm_n$. For $a=g-1,g-2,\dots,0$
define $c_a\in k[x]$ by
\[ c_a=\sum_{i\ge0}\rho_{d+2a+2+2i}\,x^i-\sum_{a<a'\le g-1}\pi_{d-2(a'-a)}\,c_{a'} . \]
Then $\varkappa=\sum_{a=0}^{g-1}x^a\otimes c_a$ and $K_\pi=-\sum_{a=0}^{g-1}c_a\,x^a$, a polynomial in $x$ of degree
at most $g-1$.
\end{proposition}
\begin{corollary}\label{cor:g1}
Let $g=1$, $h=h_1x+h_0$. For every prime element $\pi$ of degree $d\ge2$ with $\pi_d=1$,
$K_\pi=-\pi_{d-1}-\varepsilon h_1$, where $\varepsilon=1$ if $d$ is even and $\varepsilon=0$ if $d$ is odd. So $\pi$ is
a Wilson prime if and only if $\pi$ divides $E(\pi)-(\pi_{d-1}+\varepsilon h_1)D\pi$.
\end{corollary}
\begin{corollary}\label{cor:g2}
Let $g=2$ and $d\ge4$, $\pi_d=1$. Then $K_\pi=-\rho_{d+2}-(2x-\pi_{d-2})\,\rho_{d+4}$.
\end{corollary}
\begin{remark}\label{rem:known}
(a) For $p=3$, $h=0$, $f=x^3-x-1$: $E=-D^2$ and $K_\pi=-\pi_{d-1}$, so the criterion is
$\pi\mid D^2\pi+\pi_{d-1}D\pi$, which is \cite[Theorem 4(1)]{G1} (there $Dx=-y=2y$).
(b) For $p=2$, $h=1$: $D=\dd$, $E=\dhh+f'\dd$; Corollary~\ref{cor:g1} gives $K_\pi=\pi_{d-1}$, and
Corollary~\ref{cor:g2} with $f=x^5+x^3+1$ gives $K_\pi=\pi_{d-3}+\pi_{d-1}\pi_{d-2}$: this is \cite[Theorem 3]{G2}.
(c) In $\F_q[t]$, with $V$ the polynomials of degree less than $d$, the same argument applies with
$R_0=(\wp_1-\wp_2)/(t_1-t_2)\in V\otimes A$ and no correction term; it gives the vanishing of the second Hasse
derivative of $\wp$, which is Thakur's criterion \cite{T13}. We do not give the details.
\end{remark}

\section{Reduction to a linear coefficient}
Fix a prime element $\pi$ of degree $d$, $\mathbf F_\pi=A/\pi$, $\rho_\pi\colon V_d\to\mathbf F_\pi$ the bijection of
Lemma~\ref{lem:res}, and define the $k$-linear map $\delta_\pi\colon\mathbf F_\pi\to\mathbf F_\pi$ by
$\delta_\pi(\rho_\pi(v))=D(v)\bmod\pi$. Every $k$-linear endomorphism of $\mathbf F_\pi$ is uniquely
$z\mapsto\sum_{j=0}^{d-1}\lambda_jz^{q^j}$; let $\lambda_0$ be the coefficient of $z$ for $\delta_\pi$.
\begin{proposition}\label{prop:lin}
$W_d\equiv-1+\pi\lambda_0/D\pi\pmod{\pi^2}$. So $\pi$ is a Wilson prime if and only if $\lambda_0=0$.
\end{proposition}
\begin{proof}
The completion of $A$ at $\pi$ is $\mathbf F_\pi[[\pi]]$. For $a\in A$ write $a\equiv\bar a+\delta(a)\pi\pmod{\pi^2}$
with $\bar a,\delta(a)\in\mathbf F_\pi$. Then $\delta$ is a $k$-derivation with $\delta(\pi)=1$, so
$\delta=\overline{D(\cdot)}/\overline{D\pi}$ because $\Omega_{A/k}=A\omega$. The polynomial
$e(z)=\prod_{v\in V_d}(z-v)$ is $k$-linear, monic of degree $q^d$, and its coefficient of $z$ is
$\prod_{v\ne0}(-v)=(-1)^{q^d-1}W_d=W_d$ ($q^d-1$ is even if $p$ is odd, and $-1=1$ if $p=2$). Modulo $\pi$ it is $z^{q^d}-z$, so
$e(z)\equiv z^{q^d}-z+\pi g(z)\pmod{\pi^2}$ with $g$ a $k$-linear polynomial over $\mathbf F_\pi$ of degree $<q^d$. For
$v\in V_d$, $v^{q^d}\equiv\bar v\pmod{\pi^2}$, so $0=e(v)\equiv\bar v-v+\pi g(\bar v)$, i.e.\ $g(\bar v)=\delta(v)$.
Hence $g=\delta_\pi/\overline{D\pi}$ as functions on $\mathbf F_\pi$, hence as polynomials. Compare the coefficients
of $z$.
\end{proof}
\begin{lemma}\label{lem:trace}
$\tr_k(M_a\circ\delta_\pi)=\Tr_{\mathbf F_\pi/k}(a\lambda_0)$ for $a\in\mathbf F_\pi$, where $M_a$ is multiplication
by $a$. So $\lambda_0=0$ if and only if $\tr_k(M_a\circ\delta_\pi)=0$ for all $a$.
\end{lemma}
\begin{proof}
Let $\phi$ be the $q$-Frobenius. For $0<j<d$ the trace $\tr_k(M_b\phi^j)$ is $k$-linear in $b$, hence equal to
$\Tr(c_jb)$ for some $c_j$; conjugation by $M_\zeta$ gives $\Tr(c_jb)=\Tr(c_jb\zeta^{q^j-1})$ for all $b$, so
$c_j(1-\zeta^{q^j-1})=0$, and $c_j=0$ on taking $\zeta$ a generator of $\mathbf F_\pi^\times$. Finally
$\tr_k(M_b)=\Tr_{\mathbf F_\pi/k}(b)$.
\end{proof}

\section{The pairing and the kernel}
For $b,c\in A$ put $\langle b,c\rangle=-\Res_\infty(bc\,\omega/\pi)$.
\begin{lemma}\label{lem:pair}
$\langle b,c\rangle=\Tr_{\mathbf F_\pi/k}\bigl(\bar b\bar c/\overline{D\pi}\bigr)$. It induces a non-degenerate
symmetric $k$-bilinear form on $\mathbf F_\pi$ with $\langle ab,c\rangle=\langle a,bc\rangle$.
\end{lemma}
\begin{proof}
$bc\,\omega/\pi$ has poles only at $\infty$ and at the zeros of $\pi$, which are simple and form one Galois orbit. As
$d\pi=D\pi\,\omega$, the residue at a zero $Q$ is $(bc/D\pi)(Q)$. Apply the residue theorem.
\end{proof}
\begin{lemma}\label{lem:R0}
For every $a\in A$ there is a unique $R_0(a)\in A\otimes A$ with $(x_1-x_2)R_0(a)=(a_1-a_2)G$.
\end{lemma}
\begin{proof}
$C$ is geometrically integral, so $A\otimes A$ is a domain; uniqueness follows. We have
$A\otimes A/(x_1-x_2)\cong A[Y]/\bigl((Y-y)(Y+y+h)\bigr)$, with $Y$ the image of $y_2$. Let $N\in A[Y]$ represent $(a_1-a_2)G$. It vanishes at $Y=y$, because $a_1-a_2$ does, so $N=(Y-y)Q$ with
$Q\in A[Y]$. It vanishes at $Y=-y-h$, because $G=y+Y+h$; so $-w\,Q(-y-h)=0$, hence $Q(-y-h)=0$ as $w\ne0$, and
$Q$ is divisible by $Y+y+h$.
\end{proof}
\begin{lemma}\label{lem:repro}
Write $R_0=R_0(\pi)=\sum_ir_i\otimes s_i$. Then $\sum_i\langle b,s_i\rangle\,r_i\equiv b\pmod\pi$ for every $b\in A$.
\end{lemma}
\begin{proof}
As $\pi$ generates a radical ideal, it suffices to evaluate at a zero $P\in C(\bar k)$ of $\pi$, the pairing being
extended $\bar k$-linearly in the second variable. By \eqref{R0} and $\pi(P)=0$, $R_0(P,\cdot)=-\pi\cdot C_P$ with
$C_P=(y+y(P)+h(x(P)))/(x(P)-x)$, so the left side is $\Res_\infty(b\,C_P\,\omega)$. Let $\bar P$ be the conjugate
of $P$: $x(\bar P)=x(P)$, $y(\bar P)=-y(P)-h(x(P))$. The affine poles of $C_P$ are among $P,\bar P$.

If $w(P)\ne0$, then $\bar P\ne P$, $x-x(P)$ is a uniformiser at $P$ and at $\bar P$, the numerator of $C_P$ vanishes
at $\bar P$ and equals $w(P)$ at $P$. So $b\,C_P\,\omega=b\,C_P\,dx/w$ has, on the affine curve, only a simple pole at
$P$, with residue $-b(P)$.

If $w(P)=0$, then $\bar P=P$, $s=y-y(P)$ is a uniformiser at $P$, the numerator of $C_P$ is $s$, and expanding
$F(x(P)+\xi,y(P)+s)=0$ gives $\xi=x-x(P)=s^2/(f'-h'y)(P)+O(s^3)$. With $\omega=dy/(f'-h'y)$ we get again a simple pole
with residue $-b(P)$.

In both cases the residue theorem gives $\Res_\infty(b\,C_P\,\omega)=b(P)$.
\end{proof}
\begin{lemma}\label{lem:taylor}
Let $\tau\colon A\otimes A\to K[[t]]$ be the ring homomorphism $\tau(a\otimes b)=b\sum_n\dd^{(n)}a\,t^n$, and let
$D_1=D\otimes1$. For $\Phi\in A\otimes A$ write $\tau(\Phi)=\Phi_0+\Phi_1t+\cdots$. Then $\mu(\Phi)=\Phi_0$ and
$\mu(D_1\Phi)=w\,\Phi_1$. Consequently, for every $a\in A$,
\[ \mu(R_0(a))=D(a),\qquad \mu\bigl(D_1R_0(a)\bigr)=E(a); \]
in particular $E(A)\subset A$.
\end{lemma}
\begin{proof}
$\mu(\Phi)=\Phi_0$ is clear. The maps $\tau\circ D_1$ and $\tau(w_1)\,\frac{d}{dt}\circ\tau$ are derivations of
$A\otimes A$ into $K[[t]]$ over $\tau$; both vanish on $1\otimes A$ and both send $x_1$ to $\tau(w_1)$. As
$\tau(w_1)$ has constant term $w\neq0$, the relation $\tau(w_1)\,\vartheta(y_1)=\tau\bigl((f'-h'y)_1\bigr)\vartheta(x_1)$, valid for both
derivations $\vartheta$ because $F(x_1,y_1)=0$, shows that they agree on $y_1$; so they are equal, and taking constant terms gives
$\mu(D_1\Phi)=w\Phi_1$. Now $\tau(x_1-x_2)=t$, $\tau(a_1-a_2)=\dd a\,t+\dhh a\,t^2+\cdots$ and
$\tau(G)=w+(\dd y+h')t+\cdots$, so $\tau(R_0(a))=w\,\dd a+\bigl(w\,\dhh a+(\dd y+h')\dd a\bigr)t+\cdots$. Hence
$\mu(R_0(a))=w\,\dd a=D(a)$ and
$\mu(D_1R_0(a))=w^2\dhh a+(Dy+h'w)\,\dd a=E(a)$, because $Dy+h'w=f'-h'y+h'(2y+h)$.
\end{proof}
Formula \eqref{Eexp} follows from \eqref{E} by a direct computation, using $w\,\dd y=f'-h'y$ and
$w\,\dhh y=f^{[2]}-h^{[2]}y-(\dd y)^2-h'\dd y$, which give $E(y)=w\,(f^{[2]}-h^{[2]}y)$.

\section{Proof of Theorem \ref{thm:main}}
Let $R$, $\varkappa$ be as in \eqref{dec}, and write $R=\sum_jm_j\otimes t_j$, the sum over the monomials of $V_d$.
As $R-R_0\in\pi A\otimes A$, Lemma~\ref{lem:repro} gives $\sum_j\langle m_i,t_j\rangle m_j\equiv m_i\pmod\pi$, hence
$\langle m_i,t_j\rangle=\delta_{ij}$ by Lemma~\ref{lem:res}. So $\tr_k(T)=\sum_j\langle T\bar m_j,\bar t_j\rangle$ for
every endomorphism $T$ of $\mathbf F_\pi$, and with Lemma~\ref{lem:pair}
\[ \tr_k(M_a\circ\delta_\pi)=\sum_j\langle a\,D(m_j),t_j\rangle=\langle a,\Theta\rangle,\qquad
\Theta:=\sum_jD(m_j)\,t_j=\mu(D_1R). \]
By \eqref{dec} and Lemma~\ref{lem:taylor},
\[ \Theta=\mu(D_1R_0)-\mu\bigl(D_1(\pi_1\varkappa)\bigr)=E(\pi)-D\pi\cdot\mu(\varkappa)-\pi\,\mu(D_1\varkappa)
\equiv E(\pi)+K_\pi D\pi\pmod\pi . \]
By Lemmas \ref{lem:trace} and \ref{lem:pair}, $\Tr(a\lambda_0)=\langle a,\Theta\rangle=\Tr(a\,\Theta/D\pi)$ for all
$a\in\mathbf F_\pi$, so $\lambda_0=\Theta/D\pi$ in $\mathbf F_\pi$, and Proposition~\ref{prop:lin} gives the theorem. \qed

\section{Proof of Proposition \ref{prop:K} and of the corollaries}
Write $R_0=\sum_{j\in S}m_j\otimes r_j$. We have $x\,m_j=m_{j+2}$, so the coefficient of $m_n$ (first variable) in
$(x_1-x_2)R_0$ is $r_{n-2}-x\,r_n$, with $r_j=0$ for $j\notin S$. On the other side
$(\pi_1-\pi_2)G=\bigl(\pi(y+h)\bigr)_1+\pi_1y_2-\pi_2G$, where $\pi_1y_2$ has degree $d$ and $\pi_2G$ has degree at
most $\gamma\le d+1$ in the first variable (recall $\deg h(x)\le 2g<\gamma$). As $d\ge2g$, every
$j\ge d$ belongs to $S$. So for $n\ge d+2$ we get
$r_{n-2}-x\,r_n=\rho_n$, and as $R_0$ has finite support,
\[ r_j=\sum_{i\ge0}\rho_{j+2+2i}\,x^i\qquad(j\ge d), \]
in particular $r_j=0$ for $j>d+\gamma-2$. The indices $j\ge d$ with $j-d\in S$ and $j\le d+\gamma-2$ are
$j=d+2a$, $0\le a\le g-1$. For $\varkappa'=\sum_ax^a\otimes c_a$ the coefficient of $m_{d+2a}$ in $\pi_1\varkappa'$ is
$\sum_{a'\ge a}\pi_{d-2(a'-a)}c_{a'}$, which equals $r_{d+2a}$ by the definition of the $c_a$ (recall $\pi_d=1$). So
$R_0-\pi_1\varkappa'$ has no component on $m_j$ with $j-d\in S$, i.e.\ it lies in $V_d\otimes A$, and
$\varkappa=\varkappa'$ by uniqueness in \eqref{dec}. This proves Proposition~\ref{prop:K}.

For $g=2$: $c_1=\rho_{d+4}$ and $c_0=\rho_{d+2}+x\rho_{d+4}-\pi_{d-2}\rho_{d+4}$, which gives
Corollary~\ref{cor:g2}. For $g=1$: $K_\pi=-c_0=-\rho_{d+2}$. Here $f=x^3+\cdots$, and $y\cdot x^iy=x^if-h\,x^iy$. If
$d$ is odd, $m_d=x^iy$ and the terms of degree $d+2$ of $m_d(y+h)$ are $-h_1x^{i+1}y+h_1x^{i+1}y=0$, while
$m_{d-1}y=m_{d+2}$; so $\rho_{d+2}=\pi_{d-1}$. If $d$ is even, $m_d\,h$ contributes $h_1m_{d+2}$, and for $d\ge4$, $m_{d-1}=x^jy$ with $2j+3=d-1$ and
$m_{d-1}(y+h)=x^jf$ has leading term $m_{d+2}$ (for $d=2$, $\pi_1=0$); so $\rho_{d+2}=\pi_{d-1}+h_1$. The monomials $m_j$, $j\le d-2$, contribute
in degree at most $d+1$. This proves Corollary~\ref{cor:g1}. \qed

\section{Numerical verification}\label{sec:num}
The ancillary script \texttt{verify\_wilson\_hyperelliptic.py} (pure Python) treats the $17$ curves below over
$\F_p$ (prime elements are counted up to units). For every prime element $\pi$ of degree $d$ in the indicated range it computes $W_d$ modulo $\pi^2$ from the
definition (and also as a plain product when $p^d\le300$), builds $R_0$, $R$ and $\varkappa$, and checks that
$W_d\equiv-1\pmod\pi$, that $\mu(D_1R_0)=E(\pi)$ with $E$ given by \eqref{Eexp}, that $K_\pi$ agrees with
Proposition~\ref{prop:K} when $d\ge2g$, and the congruence of Theorem~\ref{thm:main}. There is no
failure on the $1377$ prime elements of degree at most the bound given in the table, of which $59$ are Wilson primes.
\begin{center}\small
\begin{tabular}{cclllccl}
$p$&$g$&$h$&$f$&$d\le$&primes&Wilson&degrees with Wilson primes\\\hline
$3$ & $1$ & $0$ & $x^{3}+2x+2$ & $6$ & $212$ & $15$ & 3, 5, 6\\
$2$ & $1$ & $1$ & $x^{3}+x+1$ & $10$ & $218$ & $12$ & 2, 5, 10\\
$5$ & $1$ & $0$ & $x^{3}+x+1$ & $4$ & $22$ & $1$ & 3\\
$7$ & $1$ & $0$ & $x^{3}+3$ & $3$ & $10$ & $2$ & 2, 3\\
$2$ & $1$ & $x$ & $x^{3}+1$ & $12$ & $184$ & $4$ & 12\\
$3$ & $1$ & $x+1$ & $x^{3}+x^{2}+1$ & $6$ & $38$ & $3$ & 3, 5\\
$5$ & $1$ & $x+2$ & $x^{3}+x^{2}+3x+1$ & $4$ & $73$ & $1$ & 3\\
$3$ & $1$ & $0$ & $x^{3}+x^{2}+2x+1$ & $6$ & $60$ & $8$ & 2, 3, 6\\
$2$ & $2$ & $1$ & $x^{5}+x^{3}+1$ & $10$ & $234$ & $7$ & 2, 4, 9\\
$3$ & $2$ & $0$ & $x^{5}+x^{2}+2$ & $6$ & $31$ & $2$ & 2\\
$5$ & $2$ & $0$ & $x^{5}+2x+1$ & $4$ & $8$ & $0$ & --\\
$2$ & $2$ & $x$ & $x^{5}+x^{2}+1$ & $10$ & $119$ & $0$ & --\\
$3$ & $2$ & $x^{2}+1$ & $x^{5}+x^{3}+x+2$ & $6$ & $20$ & $0$ & --\\
$3$ & $2$ & $x+1$ & $x^{5}+x^{3}+2$ & $6$ & $42$ & $0$ & --\\
$2$ & $3$ & $1$ & $x^{7}+x+1$ & $10$ & $43$ & $2$ & 2, 10\\
$3$ & $3$ & $0$ & $x^{7}+x+2$ & $7$ & $22$ & $2$ & 7\\
$2$ & $3$ & $x+1$ & $x^{7}+1$ & $10$ & $41$ & $0$ & --\\
\end{tabular}
\end{center}
A second program, written with the FLINT library, tested the criterion further on nine of these curves and one other
(up to degree $14$ for $p=2$, $9$ for $p=3$, $6$ for $p=5$, $5$ for $p=7$): $5334$ prime elements, no failure.
For $q=4$ see \cite{G2}. Fourteen of the $17$ curves have class number greater than one.

\section{Status and questions}
Theorem~\ref{thm:main}, Proposition~\ref{prop:K} and the corollaries are proved above. Nothing in this note has been
checked by a third party. The computations cover prime fields only, apart from the case $q=4$ of \cite{G2}. Open:
a criterion for the prime ideals of $A$ that are not principal; an expression of $K_\pi$ for $d<2g$; the set of
degrees carrying Wilson primes and their infinitude.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}